\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1.04in,vmargin=0.97in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026.\quad\href{https://doi.org/10.5281/zenodo.25731740}{doi:10.5281/zenodo.25731740}}
\hypersetup{pdftitle={A Counterexample to Oppenheimer and Snyder's Singularity Argument}}
\title[A counterexample to Oppenheimer and Snyder's argument]{A Counterexample to Oppenheimer and Snyder's Singularity Argument}
\keywords{central pressure, perfect fluids, Tolman--Oppenheimer--Volkoff equation, density cusps, Oppenheimer--Snyder collapse, Lean 4}
\begin{document}
\begin{abstract}
Oppenheimer and Snyder wrote in 1939 that if $\lambda$ fails to vanish
at least quadratically at the centre, the radial stress or $\nu'$ becomes
singular. We disprove the inference that at least one of these quantities
must be unbounded. Our counterexample is a static perfect fluid with
$\rho\propto r^{-1/2}$. Its radial stress remains finite and $\nu'\to0$,
even though $\lambda/r^2\to\infty$ and $\nu'/r\to\infty$.
For sufficiently small positive central pressure the fluid has a finite
surface and satisfies the dominant energy condition throughout its
punctured interior. More generally, we prove that a prescribed nonnegative
density admits a unique local pressure with any given finite positive
central value if and only if $\int_0^b m(r)^2r^{-5}\,\dd r<\infty$.
This is precisely the Newtonian criterion. For density comparable to
$r^{-\gamma}$ the sharp threshold is $\gamma<1$.
We verify the counterexample and the criterion in Lean~4.
\end{abstract}
\maketitle

\section{The same pressure test in two theories}
For a Newtonian sphere, the pressure drop from the centre to radius $b$
is the integral of density times gravitational acceleration. In general
relativity both pressure and the geometry of the sphere enter the force
law. We ask whether these extra terms obstruct finite central pressure
for a given mass distribution.

Use $G=c=1$ and $ds^2=e^\nu dt^2-e^\lambda dr^2-r^2d\Omega^2$.
Fix $b>0$. Let $m\in C[0,b]$, $m(0)=0$, and $m'=v$ on $(0,b)$,
where $v$ is continuous and nonnegative on $(0,b]$. Write
\[
 D=4\pi\rho=v/r^2,\qquad q=4\pi p,\qquad Q=m/r^2,\qquad
 y=e^{-\lambda}=1-2m/r .
\]
The static perfect-fluid equations reduce to
\begin{equation}\label{eq}
 N:=\nu'=\frac{2(Q+rq)}{y},\qquad
 q'=F(r,q)=-\frac{(D+q)(Q+rq)}{y}.
\end{equation}
A local pressure is a function $q\in C[0,d]\cap C^1(0,d)$ for some
$0<d\le b$ satisfying \eqref{eq} with $q\ge0$ and $2m<r$ on $(0,d)$.

\begin{theorem}\label{thm}
Fix $A>0$. A local pressure with $q(0)=A$ exists if and only if either
of the following equivalent integrals is finite,
\begin{equation}\label{test}
 \int_0^b\frac{m(r)m'(r)}{r^4}\,\dd r,\qquad
 \int_0^b\frac{m(r)^2}{r^5}\,\dd r .
\end{equation}
Any two such pressures agree on their whole overlap.
Necessarily $Q\to0$, $\lambda\to0$ and $\nu'\to0$ at the centre.
\end{theorem}
The first integrand is $4\pi\rho m/r^2$. Thus the Newtonian condition
is exact even when the central density is infinite. The restriction $A>0$
allows a positive pressure near zero. A nonnegative pressure starting at
zero can only decrease and hence must vanish identically.

\newpage
\section{Proof of Theorem~\ref{thm}}
Write $K=mv/r^4$ and $H=m^2/r^5$. Both are nonnegative and continuous
away from the origin. The basic identity is
\begin{equation}\label{id}
 (Q^2)'=2K-4H .
\end{equation}
\subhead{Necessity}
Since $0<y\le1$, equation \eqref{eq} gives the classical comparison
$-q'\ge K$ \cite[\S 3]{MV}. Integrating from $\varepsilon$ to $r<d$ and
letting $\varepsilon\downarrow0$ gives $\int_0^r K\le A-q(r)$.
Continuity away from zero then gives the first condition in \eqref{test}.

\subhead{Equivalence}
Suppose first that $K$ is integrable. For $0<s<r$ we have
$(m(s)^2)'=2s^4K(s)\le 2r^4K(s)$, with the derivative taken in $s$.
Hence $Q(r)^2\le2\int_0^r K\to0$. If instead $H$ is integrable,
monotonicity of $m$ gives
\[
 \int_r^{2r}H(s)\,\dd s\ge r\frac{m(r)^2}{(2r)^5}=\frac{Q(r)^2}{32}
 \qquad(2r\le b),
\]
so again $Q\to0$. In either case, integrating \eqref{id} and passing
to the endpoint proves both integrability statements and the identity
\begin{equation}\label{newton}
 4\pi\bigl(p_{\rm N}(0)-p_{\rm N}(r)\bigr)
 =\int_0^r K(s)\,\dd s=\frac{Q(r)^2}{2}+2\int_0^r H(s)\,\dd s ,
\end{equation}
where the first equality is the Newtonian hydrostatic equation.

\subhead{Sufficiency}
Work close enough to zero that $Q\le1$ and $r\le1/4$.
Then $y\ge1/2$. The purpose of the following primitive is to control
both the force and its dependence on pressure,
\[
 W=Q^2+4\int_0^r H(s)\,\dd s+rQ+2r,\qquad
 w=W'=2K+v/r+2-Q .
\]
Here \eqref{id} cancels the $H$ term. Since $W\to0$ and $w\ge1$, $w$ is
integrable at zero. Expand
\[
 F(r,z)=-\frac{K+(v/r+Q)z+rz^2}{y}.
\]
The inequalities $K,r\le w$ and $v/r+Q\le2w$ show that on $0\le z\le2A$
both $|F(r,z)|$ and its Lipschitz constant in $z$ are bounded by
$g(r)=2(3+8A+4A^2)w(r)$. Choose $d$ with $\int_0^d g\le\min(A,1/2)$.
The map
\[
 (Tq)(r)=A+\int_0^r F(s,q(s))\,\dd s
\]
preserves the closed ball $\|q-A\|_\infty\le A$ in $C[0,d]$ and contracts
distances by a factor at most $1/2$. Its fixed point solves \eqref{eq}.
Since $F$ decreases in $z\ge0$, the square of the difference of two
solutions is nonincreasing. This proves uniqueness throughout the overlap.
Finally $Q\to0$ gives $y\to1$ and $N\to0$. Integrating $N$ defines a
potential continuous at zero. \hfill$\square$

\subhead{Context}
Rendall and Schmidt \cite{RS} treat a prescribed equation of state.
Baumgarte and Rendall \cite{BR} study central regularity. Leibovitz \cite[before (77)]{L} considered the possibility of finite pressure at infinite density. Here the mass
profile is prescribed and density can diverge. Nakajima \cite[(30)--(31)]{Na}
gives the Newtonian power-law scaling. Joshi et al.\ \cite[(75)--(76)]{J}
give the Dehnen density and mass profiles. Theorem~\ref{thm} supplies
the local pressure test for general profiles.

\newpage
\section{Density cusps and the 1939 regularity argument}
\subhead{Two different thresholds}
Suppose $\rho$ lies between two positive multiples of $r^{-\gamma}$
near zero, where $\gamma<3$. Integrating the bounds on $v$ gives
$m\asymp r^{3-\gamma}$, so $H\asymp r^{1-2\gamma}$. Thus finite
positive central pressure is possible exactly when $\gamma<1$.
At $\gamma=1$ the integral diverges logarithmically. In the entire range
$1\le\gamma<2$, $2m/r\to0$ and $\lambda\to0$ still hold. Vanishing
of $\lambda$ alone supplies too little information about pressure.

\subhead{What follows from the radial equation}
Oppenheimer and Snyder \cite[p.~456, before (6)]{OS} discuss regularity
in a time-dependent problem. When $\lambda$ fails to vanish at least as
rapidly as $r^2$, they infer a density singularity and say that
\textquotedblleft either or both $T^1_1$ and $\nu'$ will become singular.\textquotedblright{}
Equations (4) and (5) involve time derivatives. The stated inference
uses only (2) and (3), which contain none. A static solution therefore
tests what those two equations alone imply.

Set $P=-4\pi T^1_1$, with no sign condition. The radial identity is
\begin{equation}\label{radial}
 1+2Pr^2=e^{-\lambda}(1+rN).
\end{equation}
If $|2P|, |N/r|\le C$ and $Cr^2\le 1/2$, then
\[
 |\lambda|=|\log(1+rN)-\log(1+2Pr^2)|\le4Cr^2,
\]
by the mean value theorem on $[1/2,3/2]$. Thus failure of
$\lambda=O(r^2)$ forces $T^1_1$ or $\nu'/r$ to be unbounded.
For $m,q\ge0$ and $y>0$ one has the sharper
$0\le\lambda/r^2\le\nu'/r$ from $\log(1/y)\le1/y-1$.

\subhead{Counterexample to the divergence reading}
Fix $a>0$ and let $2m=ar^{5/2}$, $0<r<a^{-2/3}$. Then
\[
 y=1-ar^{3/2},\quad D=\frac{5a}{4\sqrt r},\quad
 N=\frac{a\sqrt r+2rq}{1-ar^{3/2}},\quad
 q'=-\frac{(5a/4+\sqrt r\,q)(a/2+\sqrt r\,q)}{1-ar^{3/2}}.
\]
By Theorem~\ref{thm}, $q\to A$ for any prescribed $A>0$. Hence
\[
 \lambda/r^2\to\infty,\quad T^1_1\to-A/(4\pi),\quad
 \nu'\to0,\quad \nu'/r\to\infty,\quad q'\to-5a^2/8 .
\]
The centre remains singular. Extending $\nu'$ by zero gives an infinite
right difference quotient there, and the trace of the stress tensor diverges.
Thus a reading in terms of lost smoothness survives. Theorem~\ref{thm}
supplies the central condition $\lambda(0)=0$ used in the following step
of \cite{OS} for this static class. Their dust-collapse solution is unaffected.

\subhead{Spatial differentiability}
For $2m=ar^{3-\gamma}$, $0<\gamma<1$, substitution in
\eqref{eq} gives $q'\sim-a^2(3-\gamma)r^{1-2\gamma}/4$.
For $\gamma<1/2$ the spatial pressure $q(|\mathbf{x}|)$ is even $C^1$
at zero, since its radial derivative tends to zero. At $\gamma=1/2$
the nonzero limiting slope produces a cusp.

\newpage
\setlength{\baselineskip}{13pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
\section{A finite surface and a vacuum exterior}
\begin{theorem}\label{surface}
For $2m=ar^{5/2}$ let $0<A<5a^{4/3}/8$. The solution with
$q(0)=A$ has a first zero at a radius
\[
 0<R\le d:=\frac{8A}{5a^2}<a^{-2/3}.
\]
It satisfies $2m<r$ and $0\le q\le A<D$ on $0<r\le R$.
\end{theorem}
\begin{proof}
Put $c=5a^2/8$. In the explicit pressure equation on page~3 replace
each occurrence of $q$ on the right by $\min(A,\max(0,q))$. The resulting
function $G(r,q)$ is continuous on $[0,d]\times\mathbb R$, uniformly
Lipschitz in $q$ and satisfies $G\le-c$. For any positive Lipschitz
constant $L$ the integral map $q\mapsto A+\int_0^{\,\cdot}G(s,q(s))\,\dd s$
contracts by at most $1/2$ in the norm $\sup_{[0,d]}e^{-2Lr}|q(r)|$,
since $\int_0^r Le^{2Ls}\,\dd s=(e^{2Lr}-1)/2$.
Its solution decreases strictly and $q(d)\le A-cd=0$.
Up to the first zero the replacement leaves the equation unchanged.
Finally $D\ge5a/(4\sqrt d)>5a^{4/3}/4>A$.
\end{proof}

For an isotropic fluid these inequalities give the weak, strong and
dominant energy conditions throughout the punctured ball. Put $M=m(R)$
and normalize $e^{\nu(R)}=1-2M/R$. At the surface,
\[
 \nu'(R^-)=\frac{2M}{R(R-2M)}
 =\left.\frac{\dd}{\dd r}\log(1-2M/r)\right|_{r=R}.
\]
Thus $y$, $e^\nu$ and the normal derivative of $e^\nu$ agree with the
Schwarzschild exterior. These data give matching induced metric and
extrinsic curvature. The density jumps to zero outside.

\subhead{Field equations}
On $0<r<R$, $m,q\in C^1$ give $N\in C^1$.
Differentiating \eqref{radial} with $P=q$, using $2Dr^2=1-y-ry'$
and $2q'=-(D+q)N$, yields the angular equation\footnote{The radial
identities also give $8\pi(T^4_4-T^1_1)=e^{-\lambda}(\lambda'+\nu')/r$.
Equation (9) of \cite[p.~457]{OS} prints $e^\lambda$. Both factors preserve sign.}
\[
 8qr=2yrN'+yrN^2+2yN+y'(rN+2).
\]

\subhead{Formal verification}
The accompanying Lean~4.37.1 archive includes \texttt{Audit.lean}.
It checks both theorems, the Newtonian identity, power test, radial
bounds, counterexample and surface data from the reduced equations.
The SHA-256 of \texttt{SOURCE.sha256} begins \texttt{bea8615700334552}.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}


\begin{thebibliography}{MV}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\bibitem{BR} T. W. Baumgarte and A. D. Rendall, \href{https://doi.org/10.1088/0264-9381/10/2/014}{Regularity of spherically symmetric static solutions of the Einstein equations}, Class. Quantum Grav. \textbf{10} (1993), 327--332.
\bibitem{J} P. S. Joshi, D. Malafarina and R. Narayan, \href{https://doi.org/10.1088/0264-9381/31/1/015002}{Distinguishing black holes from naked singularities through their accretion disc properties}, Class. Quantum Grav. \textbf{31} (2014), 015002.
\bibitem{L} C. Leibovitz, \href{https://doi.org/10.1103/PhysRev.185.1664}{Spherically symmetric static solutions of Einstein's equations}, Phys. Rev. \textbf{185} (1969), 1664.
\bibitem{MV} D. Martin and M. Visser, \href{https://arxiv.org/abs/gr-qc/0306038}{Bounds on the interior geometry and pressure profile of static fluid spheres}, Class. Quantum Grav. \textbf{20} (2003), 3699--3716.
\bibitem{Na} T. Nakajima, \href{https://arxiv.org/abs/astro-ph/0607097}{Dynamical stability of cusps and cores}, arXiv:astro-ph/0607097 (2006).
\bibitem{OS} J. R. Oppenheimer and H. Snyder, \href{https://doi.org/10.1103/PhysRev.56.455}{On continued gravitational contraction}, Phys. Rev. \textbf{56} (1939), 455--459.
\bibitem{RS} A. D. Rendall and B. G. Schmidt, \href{https://doi.org/10.1088/0264-9381/8/5/022}{Existence and properties of spherically symmetric static fluid bodies with a given equation of state}, Class. Quantum Grav. \textbf{8} (1991), 985--1000.
\end{thebibliography}
\end{document}